\documentclass[11pt,a4paper]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={Sai Vemprala},pdftitle={Exact Lorentz invariance in a discrete spacetime: no correlation structure at events}]{hyperref}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\cN}{\mathcal{N}}

\newcommand{\ind}[1]{\mathbf{1}[#1]}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\SO}{SO}

\DeclareMathOperator{\OO}{O}

\title{Exact Lorentz invariance in a discrete spacetime:\\ no correlation structure at events}
\author{Sai Vemprala}
\date{28 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We ask what an exactly Lorentz-invariant discrete set of events can carry. On a Poisson sprinkling of Minkowski space of dimension $n\ge 3$ we prove a rigidity theorem: a covariant function of a tuple of sprinkled points does not depend on the sprinkling when the tuple spans a spacelike subspace of dimension at most $n-2$. Hence every covariant positive-semidefinite two-point function is white noise plus a constant, and no covariant rule, such as one depending only on the causal order, gives a state with finite $\langle\phi(e)^2\rangle$ and a non-zero commutator on sprinklings of all of Minkowski space. For a classical field whose joint law with the sprinkling is Poincar\'e invariant, the variables at two distinct events have one fixed joint law, the same for every pair of events whatever their separation or causal relation, and this law is a mixture of product laws. States that depend on a bounded region, correlators averaged over many pairs, and variables on configurations with compact stabiliser, such as causal diamonds, are not excluded.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The question}

A discrete set of events can respect Lorentz symmetry exactly. A Poisson sprinkling has a Poincar\'e-invariant law and, by the theorem of Bombelli, Henson and Sorkin \cite{BHS}, determines no preferred direction.

Having such a set of events is not yet having physics on it. Physics needs variables, and the simplest place to put a variable is at an event: a field value $\phi(e)$, a cell state, a register. On a finite causal set the field at an element is an operator with finite variance \cite{JohnstonThesis,SorkinSJ}, which a field at a point of the continuum cannot be \cite{Wightman}. We ask whether this survives, together with exact invariance, when the set of events is a sprinkling of all of Minkowski space. The variables we consider are scalars: a transformation that fixes an event does not act on the variable there. Vector-, tensor- or spinor-valued variables at events are not treated.

The answer is: only trivially. Such variables exist, independent ones for example, but for $n\ge3$ their two-point correlations carry no structure. An exactly invariant family of finite-variance variables at events has the same correlation for every pair of distinct events, and no rule that depends only on the causal order gives a quantum field with a non-zero covariant commutator a state with finite $\langle\phi(e)^2\rangle$. The reason is short. The Lorentz transformations fixing an event form a non-compact group, and for $n\ge3$ so do those fixing a spacelike pair of events. A non-compact group of linear maps acts on a Poisson process as a mixing system. So anything defined covariantly from such a configuration is constant, and a correlation that respects the symmetry must be shared equally among infinitely many partners that are far from one another. Positivity then leaves room for a constant and nothing else. Whether the variables can be dependent beyond pairs is not treated in this paper (Section~\ref{sec:open}).

\subsection{Results}

Throughout, $n\ge2$ is the spacetime dimension, $G$ is the Poincar\'e group and $\eta$ is a Poisson sprinkling of $\R^n$. A \emph{sprinkling} is a Poisson process of unit intensity, and its points are called \emph{events}; the word event is also used in its probabilistic sense, for a measurable set of configurations, where no confusion can arise. A \emph{covariant field} is a family of real variables $X_e$, one at each event $e$, whose joint law with the sprinkling is invariant under $G$.

\paragraph{Rigidity (Theorem~\ref{thm:rigidity}).} A covariant $k$-point function $W(\eta;e_1,\dots,e_k)$ is almost surely equal to a deterministic function of the Gram matrix of the tuple, for all tuples spanning a spacelike subspace of dimension at most $n-2$. For every other generic tuple there are covariant functions that do depend on the sprinkling.

\paragraph{Classification of two-point functions (Theorems~\ref{thm:nogo} and~\ref{thm:classification}).} Let $n\ge3$. Every covariant positive-semidefinite kernel $W$ on the sprinkling satisfies $W(\eta;e,e')=a\,\ind{e=e'}+c$ almost surely, with constants $a,c\ge0$. If its spacelike part tends to zero at large spacelike separation, then $c=0$.

\paragraph{Quantum fields (Corollaries~\ref{cor:causet} and~\ref{cor:nostate}).} Let $n\ge3$. No rule that depends only on the causal order, and more generally no rule that is a covariant function of the sprinkling, gives a state with finite $\langle\phi(e)^2\rangle$ and non-zero commutator on sprinklings of all of Minkowski space.

\paragraph{Classical fields (Corollaries~\ref{cor:classical} and~\ref{cor:pairs}).} Let $n\ge3$ and let $(X_e)$ be a covariant field. If $\E[X_e^2\mid\eta]$ is finite, the conditional covariance of $X_e$ and $X_{e'}$ given the sprinkling is the same constant for every pair of distinct events. The conditional joint law of $(X_e,X_{e'})$ given the sprinkling is one fixed law, the same for every pair of distinct events, whatever their separation or causal relation; it is symmetric under exchange and is a mixture of product laws. For every $n\ge2$, if the field is a covariant function of the sprinkling and of independent identically distributed marks at the events, then $X_e$ is a function of the mark of $e$ alone.

\paragraph{What is not excluded (Sections~\ref{sec:consequences} and~\ref{sec:survives}).} States that depend on a bounded region, correlators averaged over many pairs or smeared, covariant kernels that are not positive semidefinite, and variables on configurations with compact stabiliser, such as timelike pairs and causal diamonds. Section~\ref{sec:consequences} says which constructions of causal-set field theory the results touch.

\subsection{Relation to earlier work}\label{sec:earlier}

\paragraph{The continuum.} That Poincar\'e covariance rules out fields at a point is classical. A continuous function of positive type on Minkowski space that is invariant under the Lorentz group is constant \cite[Lemma~6.7]{HalvorsonMueger}. A Poincar\'e-covariant field of bounded operators $A(x)$ with a unique translation-invariant vector $\Omega$ has $A(x)\Omega$ proportional to $\Omega$ \cite[Theorem~6.10]{HalvorsonMueger}, a result attributed there to Wizimirski \cite{Wizimirski}; under translation covariance, locality and the spectrum condition the same conclusion is Wightman's \cite[Th\'eor\`eme~3.1]{Wightman}, \cite[Theorem~6.12]{HalvorsonMueger}. For Gaussian fields the same is in \cite[Proposition~2.9 and Example~2.10]{Afgoustidis}, and for spinor fields in \cite{Fedida}. Theorem~\ref{thm:classification} is the corresponding statement for a discrete random set of events. There is then no continuity to assume, the kernel may depend on the configuration and is not a function of the interval on timelike pairs, and a diagonal term is allowed; the conclusion is the continuum one plus white noise.

\paragraph{Poisson processes under non-compact groups.} The ergodic input is the zero-one law of Evans \cite{Evans}. Holroyd, Lyons and Soo \cite{HLS} construct an isometry-equivariant splitting of a Poisson process and report that, by \cite{Evans}, no equivariant thinning exists under a group of affine measure-preserving maps strictly larger than the isometry group; \cite[Proposition~4.1]{Meyerovitch} shows in general that ergodicity of a Poisson product rules out non-trivial equivariant thinnings. In the causal-set literature the corresponding results are those of \cite{BHS}, \cite{DowkerSorkin} and \cite{Hossenfelder}; Rideout and Wallden \cite{RideoutWallden}, following Brightwell and Gregory \cite{BrightwellGregory}, explain that the ``naive'' spatial distance between sprinkled points takes the same trivial value for every spacelike pair in more than two dimensions; that such a quantity cannot depend on the configuration is Theorem~\ref{thm:rigidity}(b). Kent \cite{Kent} examines in what sense models built on sprinklings are Poincar\'e invariant, and notes that a timelike pair of sprinkled points singles out a spacelike direction, an example of the sharpness statement, Theorem~\ref{thm:rigidity}(d).

While this paper was being prepared, Hamilton \cite[Lemma~2]{Hamilton} posted a proof that, at a tuple of sprinkled points spanning a spacelike subspace of dimension at most $n-2$, no prescription that depends only on the order, random or not, selects a finite non-empty set of further points; for a single point the statement is attributed there to \cite{BHS}. The tuples are those of Theorem~\ref{thm:rigidity}(a), and the argument there also rests on a boost that fixes the tuple. The statements differ: that lemma is about selecting finitely many points, and Theorem~\ref{thm:rigidity} is about the values of covariant functions. Two-point functions are not considered in \cite{Hamilton}. Alves Mendes \cite[Lemma~1]{AlvesMendes} states that a spacelike pair of sprinkled points carries intrinsically only the fact that it is unrelated, and that what is reconstructed from the other points is an unsigned invariant such as the interval; the argument given there uses the reflections that fix the pair. Theorem~\ref{thm:rigidity}(b) is a precise form of this for $n\ge3$: every measurable covariant function of a spacelike pair is almost surely a function of the interval alone. For variables that are not scalars, \cite[Theorem~2.1]{Bhatt} shows that a random $\mathrm{SL}(2,\mathbb{C})$-valued transport on the links of a sprinkling, with one law for all links and Lorentz-equivariant in distribution, is supported on the centre.

\paragraph{Causal sets.} Johnston's thesis notes that removing the dependence of the state on the region requires sprinklings of all of Minkowski space, and that extending the theory to infinite causal sets is difficult \cite[\S5.8.2 and \S4.8.2]{JohnstonThesis}. Surya, Nomaan X and Yazdi \cite{SXY} find that the Sorkin--Johnston two-point function of the full $3+1$ diamond does not agree with the Minkowski one, while binned values in an interior sub-diamond approach it as the number of points grows. Our results concern the kernel at individual pairs of elements and its diagonal, and do not contradict this (Section~\ref{sec:consequences}). Bogu\~n\'a and Krioukov \cite{BK} find that, in $2+1$ and higher dimensions, sprinkling into a finite volume biases normalised link statistics in a way that does not vanish as the region or the number of points grows, because the possible link partners of an event at fixed proper time fill a hyperbolic space, which is boundary-dominated; in $1+1$ dimensions the bias disappears. The same non-compactness is what the proof of Theorem~\ref{thm:nogo} uses. Jones \cite{Jones} argues that the Sorkin--Johnston state is the only candidate for a distinguished vacuum, and remarks in a footnote that for unbounded spacetimes the construction is to be understood as a limit. Corollary~\ref{cor:nostate} constrains what such a limit can be on a sprinkling of all of Minkowski space: it cannot be both finite on the diagonal and independent of the way the regions exhaust the space. We found no statement of Corollaries~\ref{cor:causet} and~\ref{cor:nostate}. That an element of a sprinkling has infinitely many links, spread along a hyperboloid, is the starting point of the work on nonlocality in causal-set theory: \cite{SorkinLocality} on the failure of locality and on the fluctuations that lead to an intermediate length scale, the retarded nonlocal d'Alembertian, introduced in two dimensions in \cite{SorkinLocality} and in four in \cite{BenincasaDowker}, and its generalisations \cite{DowkerGlaser,ASS}. Causal sets were proposed in \cite{BLMS87}, and the argument that sprinklings respect Lorentz symmetry, with the swerves model of particle motion, is in \cite{DHS}. An algebraic formulation of field theory on causal sets, with a discussion of the Sorkin--Johnston state, is in \cite{DableHeath}, and the prescription that builds the field from a Green function alone, which Corollary~\ref{cor:causet} formalises as a rule, is in \cite{SorkinGreen}. Section~\ref{sec:consequences} says which of these constructions our results touch.

\section{Setting and tools}\label{sec:setting}

\subsection{Notation}\label{sec:notation}

$\R^n$ carries the bilinear form $B(x,y)=x_0y_0-x_1y_1-\dots-x_{n-1}y_{n-1}$ and the quadratic form $Q(x)=B(x,x)$. A non-zero $x$ is \emph{timelike}, \emph{spacelike} or \emph{null} as $Q(x)$ is positive, negative or zero. $H=\SO^+(n-1,1)$ is the connected Lorentz group and $G=\R^n\rtimes H$ the Poincar\'e group, with $(a,h)x=hx+a$ and $(a,h)(a',h')=(a+ha',hh')$.

A \emph{boost} is a one-parameter subgroup $(b_s)_{s\in\R}$ of $H$ attached to a Lorentzian $2$-plane $P$ with null basis $n_+,n_-$, normalised by $B(n_+,n_-)=1$:
\[
 b_s n_+=e^{s}n_+,\qquad b_s n_-=e^{-s}n_-,\qquad b_s w=w\quad (w\in P^\perp).
\]
Writing $x=\alpha n_++\beta n_-+w$ with $w\in P^\perp$ gives $\alpha=B(x,n_-)$, $\beta=B(x,n_+)$, $Q(x)=2\alpha\beta+Q(w)$ and $Q(w)\le0$.

Throughout, $\eta$ denotes a Poisson point process of unit intensity on $\R^n$ (a \emph{sprinkling}), regarded as a random locally finite subset of $\R^n$; its points are called \emph{events}. We write $\omega+\delta_x$ for the configuration $\omega$ with the point $x$ added.

\subsection{Three elementary lemmas}\label{sec:lemmas}

\begin{lemma}[separation along a boost orbit]\label{lem:sep}
Let $K\subset\R^n$ and $0<a\le A$ be such that $a\le\alpha\le A$ and $a\le\beta\le A$ on $K$, or such that both coordinates lie in $[-A,-a]$ on $K$. Then for all $x,y\in K$ and $s,t\in\R$,
\[
 Q(b_sx-b_ty)\le 4A^2-2a^2e^{\abs{s-t}} .
\]
A point $u_0$ has a neighbourhood $K$ of this kind if and only if $B(u_0,n_+)B(u_0,n_-)>0$. For a given $u_0$, a plane $P$ with this property exists if $u_0$ is timelike, or if $u_0$ is spacelike and $n\ge3$.
\end{lemma}

\begin{proof}
Put $r=s-t$ and write $y=\alpha'n_++\beta'n_-+w'$. Since $b_t$ is an isometry,
\begin{align*}
 Q(b_sx-b_ty)=Q(b_rx-y)&=2(\alpha e^{r}-\alpha')(\beta e^{-r}-\beta')+Q(w-w')\\
 &=2\bigl(\alpha\beta+\alpha'\beta'-\alpha\beta'e^{r}-\alpha'\beta e^{-r}\bigr)+Q(w-w').
\end{align*}
All four products lie in $[a^2,A^2]$ and $Q(w-w')\le0$, which gives the bound.

If $u_0$ is timelike take any Lorentzian plane through $u_0$; then $w=0$ and $2\alpha\beta=Q(u_0)>0$. If $u_0$ is spacelike and $n\ge3$, choose a unit timelike $\tau$ with $B(\tau,u_0)\ne0$ and a unit vector $d$ orthogonal to both $\tau$ and $u_0$; it exists because $n\ge3$, and it is spacelike because $\tau^\perp$ is negative definite. With $P=\spn(\tau,d)$ the component of $u_0$ in $P$ is $B(u_0,\tau)\tau$, which is timelike, so $\alpha\beta>0$.
\end{proof}

In $n=2$ a spacelike $u_0$ has $\alpha\beta<0$, and the same computation gives $Q(b_sx-b_ty)\ge 2a^2e^{\abs{s-t}}-4A^2$: boosted copies of a spacelike vector are mutually timelike.

\begin{lemma}[Bessel]\label{lem:bessel}
Let the Hermitian matrix with first row $(V,\bar a_1,\dots,\bar a_m)$ and lower-right block $\mathsf G=(\mathsf G_{ij})$ be positive semidefinite. Then
\[
 \sum_{i}\abs{a_i}^2\;\le\; V\,\lambda_{\max}(\mathsf G)\;\le\; V\Bigl(\max_i \mathsf G_{ii}+(m-1)\max_{i\ne j}\abs{\mathsf G_{ij}}\Bigr).
\]
\end{lemma}

\begin{proof}
Realise the matrix as the Gram matrix of vectors $e,f_1,\dots,f_m$ with $a_i=\ip{f_i}{e}$. Then
$\sum_i\abs{a_i}^2=\ip{\sum_i a_if_i}{e}\le\sqrt V\,\norm{\sum_ia_if_i}\le\sqrt V\,\bigl(\lambda_{\max}(\mathsf G)\sum_i\abs{a_i}^2\bigr)^{1/2}$.
The second inequality is Gershgorin's.
\end{proof}

\begin{lemma}[mixing]\label{lem:mixing}
Let $g$ be an affine map of $\R^n$ preserving Lebesgue measure, with $\vol(A\cap g^kB)\to0$ as $k\to\infty$ for all bounded Borel sets $A,B$. Then every $g$-invariant measurable function of $\eta$ is almost surely constant. The same holds if the points of $\eta$ carry independent identically distributed marks. The hypothesis holds for $g=T_ab_sT_{-a}$ with $s\ne0$, where $T_a$ is translation by $a$.
\end{lemma}

\begin{proof}
For events $E,E'$ determined by $\eta$ inside bounded sets $A,A'$, let $E''$ be the event $g^kE'$ evaluated after deleting the points of $\eta$ in $O_k=A\cap g^kA'$. Then $E''$ is independent of $E$ and differs from $g^kE'$ only if $\eta(O_k)>0$, so
$\abs{\PP(E\cap g^kE')-\PP(E)\PP(E')}\le 2\vol(O_k)\to0$.
Local events are dense in the measure algebra, so $g$ is mixing and invariant functions are constant. For the boost, a point of $A\cap b_{ks}A'$ has $\abs\beta\le Ce^{-ks}$ with $\alpha$ and $w$ bounded, so the volume is $O(e^{-ks})$.
\end{proof}

For linear maps and unmarked processes Lemma~\ref{lem:mixing} is contained in a theorem of Evans \cite[Theorem~1.1]{Evans}: for a closed group of linear maps of determinant $\pm1$ acting on a non-deterministic L\'evy noise on $\R^d$, $d\ge2$, the invariant $\sigma$-field is trivial exactly when the group is non-compact. We include the short proof because we use affine maps and marks.

\subsection{The Mecke formula}\label{sec:mecke}

For measurable $h\ge0$ \cite{Mecke67}, \cite[Chapter~4]{LastPenrose},
\begin{equation}\label{eq:mecke}
 \E\!\!\sum_{\substack{e_1,\dots,e_k\in\eta\\ \text{distinct}}}\!\! h(\eta;e_1,\dots,e_k)
 =\int \E\, h\bigl(\eta+\delta_{x_1}+\dots+\delta_{x_k};x_1,\dots,x_k\bigr)\,dx_1\cdots dx_k .
\end{equation}
Two consequences are used repeatedly. A translation-invariant property that holds almost surely for $\eta$ holds almost surely for $\eta^0=\eta+\delta_0$. And a property of $k$-tuples that holds almost surely for $\eta+\delta_{x_1}+\dots+\delta_{x_k}$, for Lebesgue-almost every $(x_1,\dots,x_k)$, holds almost surely for all $k$-tuples of distinct points of $\eta$.

\subsection{Covariant functions}\label{sec:covariant}

Let $\cN$ be the space of locally finite subsets of $\R^n$.

\begin{definition}\label{def:cov}
A \emph{covariant $k$-point function} is a measurable complex function $W(\omega;e_1,\dots,e_k)$ of $\omega\in\cN$ and distinct points $e_i\in\omega$ such that $W(g\omega;ge_1,\dots,ge_k)=W(\omega;e_1,\dots,e_k)$ for all $g\in G$.
\end{definition}

Any function of the causal order on $\omega$ and of the positions of $e_1,\dots,e_k$ within that order is covariant. So are the conditional moments $\E[X_{e_1}\cdots X_{e_k}\mid\eta]$ of a field $(X_e)_{e\in\eta}$ whose joint law with $\eta$ is $G$-invariant, after modification on a null set: a function that is invariant almost everywhere under each element of a locally compact second countable group agrees almost everywhere with a strictly invariant one \cite[Lemma~2.2.16]{Zimmer}.

\section{Rigidity on sprinklings}\label{sec:rigidity}

For a tuple $x=(x_1,\dots,x_k)$ of distinct points let $V(x)=\spn\{x_i-x_1\}$. We say that $x$ is of \emph{non-compact type} if $Q$ is negative definite on $V(x)$ (or $V(x)=0$) and $\dim V(x)\le n-2$, and of \emph{compact type} if $V(x)$ contains a timelike vector, or $Q$ is negative definite on $V(x)$ and $\dim V(x)=n-1$. The remaining tuples, on which the restriction of $Q$ to $V(x)$ is degenerate, form a Lebesgue-null set.

The names refer to the stabiliser of $x$ in $G$. It consists of the Lorentz transformations about $x_1$ that fix $V(x)$ pointwise. For tuples on which $Q$ is non-degenerate it is non-compact exactly when $V(x)^\perp$ contains a Lorentzian $2$-plane. Degenerate tuples, such as null pairs, can also have non-compact stabilisers; they form a null set and play no role. The generic tuples of non-compact type are:
\begin{center}
\begin{tabular}{cl}
\toprule
$n$ & non-compact type\\
\midrule
$2$ & single events\\
$3$ & single events, spacelike pairs\\
$4$ & single events, spacelike pairs, triples spanning a spacelike plane\\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}[rigidity]\label{thm:rigidity}
Let $W$ be a covariant $k$-point function.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a $G$-invariant measurable function $F$ on tuples of non-compact type such that, almost surely, $W(\eta;e)=F(e)$ for every tuple $e$ of points of $\eta$ of non-compact type. $F$ depends only on the Gram matrix $\bigl(B(e_i-e_1,e_j-e_1)\bigr)_{i,j}$.
\item For $k=1$, $W(\eta;e)=v$ for a constant $v$. For $k=2$ and $n\ge3$ there is a measurable $F$ on $(-\infty,0)$ with $W(\eta;e,e')=F(Q(e-e'))$ for all spacelike pairs, and $W(\eta;e,e')=W(\eta;e',e)$ for such pairs.
\item If the points carry independent identically distributed marks, the same holds with $F$ a function of the Gram matrix and of the marks of $e_1,\dots,e_k$.
\item Sharpness: there is a covariant $k$-point function $W_0$ such that $W_0(\eta+\delta_{x_1}+\dots+\delta_{x_k};x)$ is a non-constant random variable for every tuple $x$ of compact type.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Fix $x$ of non-compact type and a Lorentzian plane $P\subset V(x)^\perp$. The map $g=T_{x_1}b_sT_{-x_1}$, with $b_s$ the boost of $P$ and $s\ne0$, fixes every $x_i$. Put $f_x(\omega)=W(\omega+\delta_{x_1}+\dots+\delta_{x_k};x)$. Covariance gives $f_x(g\omega)=f_x(\omega)$, so by Lemma~\ref{lem:mixing} $f_x(\eta)$ is almost surely equal to a constant $F(x)$. Applying this to the arctangent of the real and imaginary parts and using Fubini's theorem shows that $F$ is measurable. For $g'\in G$, $f_{g'x}(\eta)=f_x(g'^{-1}\eta)$ has the same law as $f_x(\eta)$, so $F(g'x)=F(x)$. By the Mecke formula \eqref{eq:mecke},
\[
 \E\!\!\sum_{\substack{e\in\eta^k\ \text{distinct, in a bounded set,}\\ \text{of non-compact type}}}\!\!\ind{W(\eta;e)\ne F(e)}=\int\PP\bigl(f_x(\eta)\ne F(x)\bigr)\,dx=0 .
\]
Two tuples of non-compact type with equal Gram matrices are related by an isometry of $Q$, by Witt's theorem. It can be corrected by an isometry of $V^\perp$ so as to lie in $H$, because $\OO(V^\perp)$ meets every component of $\OO(Q)$ when $V^\perp$ is Lorentzian. So $F$ is a function of the Gram matrix.

(b) For $k=1$ the Gram matrix is empty. For $k=2$ it is the number $Q(e-e')$. If $n\ge3$ and $w$ is spacelike then $-w=hw$ for some $h\in H$, so the pairs $(0,w)$ and $(w,0)$ lie in one $G$-orbit and $F$ takes the same value on both.

(c) The marked process is a Poisson process on $\R^n\times(\text{mark space})$, and Lemma~\ref{lem:mixing} applies conditionally on the marks of the $k$ added points.

(d) Let $C(x)=\conv(x)+\{w\in V(x)^\perp:\abs{Q(w)}\le1\}$, and let $W_0(\omega;x)=\omega(C(x))$, the number of points of $\omega$ in $C(x)$, if $C(x)$ is bounded, and $W_0=0$ otherwise. Then $C(gx)=gC(x)$, so $W_0$ is covariant. If $x$ is of compact type, $Q$ is definite on $V(x)^\perp$, so $C(x)$ is bounded with positive volume and $W_0(\eta+\sum_i\delta_{x_i};x)-k$ is Poisson with positive mean.
\end{proof}

\paragraph{Remarks.}
(i) For $k=1$ the theorem says that a sprinkling carries no covariantly defined local variable. It points the same way as the theorem of Bombelli, Henson and Sorkin \cite{BHS} that no direction can be associated to a point, and as the results of Dowker and Sorkin \cite{DowkerSorkin}, and it covers every measurable covariant scalar quantity at once. As we read them, none of the three statements implies another. Bombelli, Henson and Sorkin \cite{BHS} exclude equivariant maps from sprinklings to directions because the space of directions carries no invariant probability measure; no ergodicity is used. The zero-one law of Dowker and Sorkin \cite{DowkerSorkin} is for properties of a sprinkling that are invariant under a group containing a translation. The case $k=1$ here concerns scalars attached to a sprinkled point, and it needs the ergodicity of the boosts fixing that point on the sprinkling seen from it, which is the mixing of \cite{Evans}. Given \cite{Evans} and the Mecke formula it is a two-line corollary (the mixing of Lemma~\ref{lem:mixing} is an instance of the classical fact that the Poisson process over a transformation of zero type is mixing; see \cite[Theorem~3.4 of the arXiv version]{Roy}); \cite[Proposition~4.1]{Meyerovitch} shows in general that ergodicity of a Poisson product rules out non-trivial equivariant thinnings.

(ii) For a spacelike pair in $n\ge3$ every covariantly defined region is either null or of infinite volume, so every count attached to the pair is $0$ or $\infty$. Part (a) says more: every finite-valued covariant quantity of the pair is a fixed number.

(iii) In $n=2$ a spacelike pair has trivial stabiliser, and the number of sprinkled points in the causal diamond having the pair as its spacelike diagonal is a non-constant covariant function.

\section{Two-point functions: the no-go and the classification}\label{sec:twopoint}

\subsection{Statement}\label{sec:statement}

Let $W$ be a covariant two-point function, extended to the diagonal by a covariant one-point function $W(\omega;e,e)$. We call $W$ \emph{positive semidefinite} if, almost surely, the matrix $\bigl(W(\eta;e_i,e_j)\bigr)_{i,j}$ is Hermitian positive semidefinite for every finite set of points of $\eta$.

By Theorem~\ref{thm:rigidity}(b), for $n\ge3$ there are a constant $v\ge0$ and a real measurable $F$ on $(-\infty,0)$ with $W(\eta;e,e)=v$ and $W(\eta;e,e')=F(Q(e-e'))$ at spacelike separation.

\medskip\noindent\textbf{Spacelike clustering.} \emph{For every $c>0$ there is $M$ such that $\abs{F(q)}<c$ for almost every $q<-M$.}

\medskip
Since $W(\eta+\delta_0+\delta_w;0,w)$ is almost surely the number $F(Q(w))$, this is the same as: $\PP\bigl(\abs{W(\eta+\delta_0+\delta_w;0,w)}\ge c\bigr)\to0$ as $Q(w)\to-\infty$, outside a null set of $w$. Clustering in probability and sure clustering coincide.

\begin{theorem}[no-go]\label{thm:nogo}
Let $n\ge3$ and let $W$ be a covariant positive-semidefinite two-point function with spacelike clustering. Then almost surely
\[
 W(\eta;e,e')=v\,\ind{e=e'}\qquad\text{for all }e,e'\in\eta .
\]
\end{theorem}

Nothing is assumed about $W$ on timelike pairs, where it may depend on the sprinkling.

\subsection{Proof of Theorem~\ref{thm:nogo}}\label{sec:proofnogo}

If $v=0$ the $2\times2$ minors force $W=0$, so let $v>0$. By Section~\ref{sec:mecke} the conclusions of Theorem~\ref{thm:rigidity}(b), positive semidefiniteness and the clustering bound hold almost surely for $\eta^0=\eta+\delta_0$ and all its points. Almost surely no two points of $\eta^0$ are null separated, and none have $Q(e-e')$ in a given Lebesgue-null set of values, because the expected number of such pairs in a bounded window is zero. So statements about $F(q)$ for almost every $q$ hold for all pairs.

\emph{Step 1: $F=0$ almost everywhere.} Suppose $A_c=\{q<0:\abs{F(q)}\ge c\}$ has positive measure for some $c>0$. The spacelike region is covered by countably many open sets $K$ as in Lemma~\ref{lem:sep}, so one of them has $\kappa:=\vol(K\cap Q^{-1}(A_c))>0$. Put $\eps=c^2/(2v)$, take $M$ from the clustering hypothesis for $\eps$, and choose $L$ with $4A^2-2a^2e^{L}<-M$. The blocks $K_j=b_{jL}K$, $j=1,\dots,m$, are pairwise disjoint, and for $x\in K_i$, $y\in K_j$ with $i\ne j$ Lemma~\ref{lem:sep} gives $Q(x-y)<-M$.

Let $J$ be the set of $j\le m$ with $\eta(K_j\cap Q^{-1}(A_c))>0$, and pick $e_j$ in that set for $j\in J$. Almost surely: $\abs{W(\eta^0;0,e_j)}=\abs{F(Q(e_j))}\ge c$; $W(\eta^0;e_j,e_j)=v$; and $\abs{W(\eta^0;e_i,e_j)}=\abs{F(Q(e_i-e_j))}<\eps$ for $i\ne j$. Lemma~\ref{lem:bessel} applied to the points $0$ and $e_j$, $j\in J$, gives
\[
 \abs J\,c^2\le v\,(v+\abs J\eps)=v^2+\abs J\,c^2/2,\qquad\text{so}\qquad \abs J\le 2v^2/c^2 .
\]
But $Q^{-1}(A_c)$ is Lorentz invariant, so the sets $K_j\cap Q^{-1}(A_c)$ are disjoint with volume $\kappa$ each, and $\abs J$ is binomial with parameters $m$ and $1-e^{-\kappa}$. For large $m$ it exceeds $2v^2/c^2$ with positive probability. This contradiction shows that $A_c$ is null for every $c>0$.

Consequently, almost surely $W(\eta^0;e,e')=0$ for every spacelike pair of points of $\eta^0$.

\emph{Step 2: timelike pairs.} Fix $c>0$ and let $S(\omega)=\{e\in\omega:Q(e)>0,\ \abs{W(\omega+\delta_0;0,e)}\ge c\}$. Then $S(h\omega)=hS(\omega)$ for $h\in H$. Suppose $S(\eta)$ is non-empty with positive probability. The timelike region is covered by countably many sets $K$ as in Lemma~\ref{lem:sep}, so $p:=\PP(S(\eta)\cap K\ne\emptyset)>0$ for one of them. Choose $L$ with $4A^2-2a^2e^{L}<0$ and let $K_j=b_{jL}K$. Points in different blocks are spacelike separated. Since the law of $\eta$ is Lorentz invariant and $S$ is covariant, $\PP(S(\eta)\cap K_j\ne\emptyset)=p$ for every $j$.

Let $J$ be the set of $j\le m$ with $S(\eta)\cap K_j\ne\emptyset$ and pick $e_j$ there. The Gram block of the $e_j$ is $v$ times the identity by Step~1, and $\abs{W(\eta^0;0,e_j)}\ge c$. Lemma~\ref{lem:bessel} gives $\abs J c^2\le v^2$, hence $mp=\E\abs J\le v^2/c^2$ for every $m$, so $p=0$.

Thus $W(\eta^0;0,e)=0$ for all $e\in\eta$ almost surely, and the Mecke formula transfers this to all pairs of points of $\eta$. \qed

\subsection{Remarks on the hypotheses}\label{sec:remarks}

(i) \emph{Without clustering a constant survives.} $W=a\,\ind{e=e'}+c$ with $a,c\ge0$ is covariant and positive semidefinite. Theorem~\ref{thm:classification} below shows that there is nothing else.

(ii) \emph{Positivity cannot be dropped.} The link indicator, or any function of the number of points in the causal interval, is covariant, vanishes at spacelike separation and is not positive semidefinite. The retarded propagators of \cite{Johnston08} and the nonlocal d'Alembertians of \cite{BenincasaDowker,DowkerGlaser,ASS} are covariant kernels that are not positive semidefinite. Theorem~\ref{thm:nogo} says nothing about them.

(iii) \emph{Only spacelike clustering is used.} Step~2 needs no decay in timelike directions.

(iv) \emph{$n=2$.} The stabiliser of a spacelike pair is trivial and Step~1 is unavailable. The conclusion still holds, in every $n\ge2$, under the stronger hypothesis that for every $\eps$ there is $M$ with $\abs{W(\eta;e,e')}\le\eps$ whenever $\abs{Q(e-e')}\ge M$, almost surely. The proof is Step~2 applied to both timelike and spacelike targets, using the remark after Lemma~\ref{lem:sep} for the latter and the bound $\abs Jc^2\le v(v+\abs J\eps)$.

(v) \emph{Marks.} With independent colour marks, $v\,\ind{e=e'}+\kappa\,\ind{\text{same colour}}$ is covariant and positive semidefinite, and does not cluster.

\subsection{Consequences}\label{sec:consequences}

\begin{corollary}[automatic locality]\label{cor:locality}
For $n\ge3$, every covariant Hermitian two-point function is real and symmetric at spacelike separation. In particular $W(e,e')-W(e',e)$ vanishes outside the light cone without being assumed to.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:rigidity}(b).
\end{proof}

\begin{corollary}[quantum fields on causal sets]\label{cor:causet}
Let $n\ge3$. Suppose a rule assigns to every causal set $C$, in a class closed under order isomorphism and containing almost every sprinkling of $\R^n$, a Hermitian positive-semidefinite kernel $W_C$ on $C$, depending measurably on the sprinkling and only on the order: $W_{C'}(\theta e,\theta e')=W_C(e,e')$ for every order isomorphism $\theta:C\to C'$. If the covariant two-point function $(\eta;e,e')\mapsto W_\eta(e,e')$ has spacelike clustering in the sense of Section~\ref{sec:statement}, then $W_C(e,e')=v\,\ind{e=e'}$ for almost every sprinkling. In particular $\im W_C=0$.
\end{corollary}

So there is no such rule for a field with $[\phi(e),\phi(e')]=i\Delta(e,e')$ and $\Delta$ not identically zero. This includes the scalar field of \cite{JohnstonThesis}, massless or massive, whose $\Delta$ takes one fixed non-zero value, up to sign, on every linked pair.

\begin{proof}
Poincar\'e transformations are order isomorphisms between sprinklings, so $(\eta;e,e')\mapsto W_\eta(e,e')$ is covariant, and Theorem~\ref{thm:nogo} applies. Then $\Delta=2\im W=0$.
\end{proof}

The corollary concerns sprinklings of all of $\R^n$. On a finite region the Sorkin--Johnston construction gives a state that depends on the region. Corollary~\ref{cor:nostate} below removes the clustering assumption, so these states cannot converge, as the region grows, to any limit that is covariant and finite on the diagonal.

\emph{What Corollaries~\ref{cor:causet} and~\ref{cor:nostate} exclude, and what they leave alone.} A limit of the Sorkin--Johnston functions along an exhaustion of Minkowski space by regions is covariant exactly when it is the same for the exhaustion and for each of its images under the Poincar\'e group. So for $n\ge3$ one of three things happens along an exhaustion: the diagonal diverges, the limit does not exist, or it exists and changes when the exhaustion is moved by a Poincar\'e transformation (for diamonds: when their rest frame or their centre is changed). The corollaries concern the kernel at individual pairs of elements. They do not exclude that averages of $W$ over many pairs at a given separation converge to the continuum two-point function, which is what the results of \cite{SXY} for an interior sub-diamond suggest. They need the finite diagonal: on the Weyl algebra of $(\eta,\Delta)$ the state that vanishes on every non-trivial Weyl operator is invariant, and it has no two-point function. And they need covariance: on every countable causal set, states with a finite two-point function and $\im W=\Delta/2$ exist once positive weights $w_e$ on the elements may be chosen. If the weights are such that (as is always possible) the matrix $M=(w_e\,\Delta(e,f)\,w_f)$ is Hilbert--Schmidt, then
\[
 W(e,f)=\frac{(M^{\mathsf T}M)^{1/2}(e,f)+i\,M(e,f)}{2\,w_e\,w_f}
\]
is one: $(M^{\mathsf T}M)^{1/2}$ is real and symmetric, and $(M^{\mathsf T}M)^{1/2}+iM$ is the absolute value of the Hermitian matrix $iM$ plus that matrix, which is positive semidefinite. So the algebra of the field is defined covariantly, and for $n\ge3$ and $\Delta\ne0$ no covariant rule gives it a state with a finite two-point function: such a state has to use something that the sprinkling does not determine covariantly, such as the weights here, or a region.

The standard constructions of causal-set field theory stand as follows.

\begin{center}\small
\begin{tabular}{p{0.34\textwidth}p{0.15\textwidth}p{0.42\textwidth}}
\toprule
Construction & Touched by Corollaries~\ref{cor:causet} and~\ref{cor:nostate}? & Why\\
\midrule
The Sorkin--Johnston state on a sprinkling of a bounded region & No & The region breaks the symmetry. What is excluded is an infinite-volume limit that is finite on the diagonal and independent of the exhaustion\\
Binned or smeared correlators compared with the Minkowski function & No & The statements are about individual pairs of elements\\
Retarded propagators \cite{Johnston08}, the Pauli--Jordan function, nonlocal d'Alembertians \cite{BenincasaDowker,DowkerGlaser,ASS} & No & They are covariant kernels that are not positive semidefinite (Remark~(ii) of Section~\ref{sec:remarks})\\
A state for a commutator function $\Delta\ne0$ built covariantly from the order, the Green functions of nonlocal d'Alembertians with any intermediate length scale included & Yes & Corollary~\ref{cor:nostate}: no rule depending only on the order gives such a state with finite diagonal\\
Swerves and other particle models \cite{DHS} & No & A particle carries a timelike momentum, and an event together with a timelike direction has compact stabiliser, so nothing here applies\\
Sprinklings of de Sitter space & Not covered & The stabiliser of a point is again non-compact, so an analogue is plausible (Section~\ref{sec:open})\\
\bottomrule
\end{tabular}
\end{center}

\begin{corollary}[classical fields]\label{cor:classical}
Let $(\eta,X)$ be a sprinkling with a real field $X=(X_e)_{e\in\eta}$, with $G$-invariant joint law. In (a) and (b) let $n\ge3$; (c) holds for every $n\ge2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\E[X_e^2\mid\eta]$ is finite and the kernel $\Cov(X_e,X_{e'}\mid\eta)$ has spacelike clustering in the sense of Section~\ref{sec:statement}, then $\Cov(X_e,X_{e'}\mid\eta)=0$ for all $e\ne e'$.
\item If this clustering holds for $\varphi(X_e)$ in place of $X_e$, for every bounded measurable $\varphi$, then $X_e$ and $X_{e'}$ are conditionally independent given $\eta$ for all $e\ne e'$.
\item If $X_e=\Psi(\eta,m;e)$ is a covariant function of the sprinkling and of independent identically distributed marks $m$, then $X_e$ is a function of the mark of $e$ alone. The field is then independent across events, to all orders.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) $\E[X_e\mid\eta]$ is a covariant one-point function, hence a constant, and the conditional covariance is a covariant positive-semidefinite kernel. Apply Theorem~\ref{thm:nogo}. (b) For bounded real $\varphi,\psi$, the conditional covariance kernels of $\chi(X_e)$ with $\chi=\varphi$, $\psi$, $\varphi+\psi$ and $\varphi+i\psi$ are covariant, Hermitian and positive semidefinite. By Theorem~\ref{thm:rigidity}(b) each is real and symmetric at spacelike separation, so for $\chi=\varphi+i\psi$ the antisymmetric cross term vanishes there and the kernel clusters by the hypothesis on $\varphi$ and $\psi$. Theorem~\ref{thm:nogo}, which covers complex Hermitian kernels, and polarisation give $\E[\varphi(X_e)\psi(X_{e'})\mid\eta]=\E\varphi(X_e)\,\E\psi(X_{e'})$ for $e\ne e'$. A countable family of pairs $(\varphi,\psi)$ determines the joint law. (c) is Theorem~\ref{thm:rigidity}(c) with $k=1$.
\end{proof}

Part (c) covers every model in which the state at an event is computed by a covariant rule from independent marks carried by the points. Corollary~\ref{cor:pairs} below removes the clustering assumptions of (a) and (b).

\subsection{Classification without clustering}\label{sec:classification}

The clustering hypothesis of Theorem~\ref{thm:nogo} can be removed. What remains is a constant.

\begin{theorem}[classification]\label{thm:classification}
Let $n\ge3$ and let $W$ be a covariant positive-semidefinite two-point function on a Poisson sprinkling. Then there are constants $a,c\ge0$ such that almost surely
\[
 W(\eta;e,e')=a\,\ind{e=e'}+c\qquad\text{for all }e,e'\in\eta .
\]
\end{theorem}

\begin{proof}
Let $v$ and $F$ be as in Section~\ref{sec:statement}.

\emph{Step A: a deterministic condition on $F$.} Call an $m$-tuple $y=(y_1,\dots,y_m)$ of points of $\R^n$ \emph{mutually spacelike} if every difference $y_i-y_j$, $i\ne j$, is spacelike, and let $\mathsf M(y)$ be the $m\times m$ matrix with entries $v$ on the diagonal and $F(Q(y_i-y_j))$ off it. Apply the Mecke formula to the indicator that an $m$-tuple of points of $\eta$ is mutually spacelike and that the matrix $\bigl(W(\eta;e_i,e_j)\bigr)$ either fails to be positive semidefinite or differs from $\mathsf M(e)$. Its expectation is zero by hypothesis and by Theorem~\ref{thm:rigidity}(b). Hence $\mathsf M(y)$ is positive semidefinite for Lebesgue-almost every mutually spacelike $m$-tuple $y$. In particular $\abs F\le v$ almost everywhere.

\emph{Step B: restriction to a spatial slab.} Write $y_i=(t_i,x_i)$ with $x_i\in\R^{n-1}$. If $\abs{x_i-x_j}>\eps$ for all $i\ne j$ and $t\in[0,\eps]^m$, then $y$ is mutually spacelike and $Q(y_i-y_j)=(t_i-t_j)^2-\abs{x_i-x_j}^2$. By Fubini's theorem, for almost every such $x$ the matrix $\mathsf M(y)$ is positive semidefinite for almost every $t\in[0,\eps]^m$. Averaging over $t$, the matrix with entries $v$ on the diagonal and $F_\eps(\abs{x_i-x_j})$ off it is positive semidefinite, where
\[
 F_\eps(r)=\eps^{-2}\int_0^\eps\!\!\int_0^\eps F\bigl((t-t')^2-r^2\bigr)\,dt\,dt'=\int_0^{\eps^2}F(u-r^2)\,w_\eps(u)\,du ,
\]
with $w_\eps(u)=\eps^{-2}w_1(u/\eps^2)$ and $w_1(u)=u^{-1/2}-1$ on $(0,1)$. The kernel $w_1$ has integral one and is dominated by the even, decreasing, integrable function $w_1(\abs u)$. Extending $F$ by zero to a bounded function on $\R$, the differentiation theorem for approximate identities with such a majorant \cite[Ch.~I, Theorem~1.25]{SteinWeiss}, \cite[Ch.~III, \S2.2]{Stein} gives $F_\eps(r)\to F(-r^2)$ as $\eps\to0$ at every Lebesgue point of $F$, hence for almost every $r$. That the kernel is one-sided and unbounded at $0$ does not matter. Letting $\eps\to0$ along $1/k$: with $f(r)=F(-r^2)$, for almost every $m$-tuple $x$ of distinct points of $\R^{n-1}$ the matrix
\begin{equation}\label{eq:slabmatrix}
 \bigl(v\,\ind{i=j}+f(\abs{x_i-x_j})\,\ind{i\ne j}\bigr)_{i,j\le m}
\end{equation}
is positive semidefinite.

\emph{Step C: $F$ agrees almost everywhere with a continuous function that has a limit at infinity.} Let $h$ be continuous with compact support on $\R^{n-1}$, let $\rho$ be a continuous probability density that is positive on the support of $h$, let $X_1,\dots,X_m$ be independent with density $\rho$, and let $c_i=h(X_i)/\rho(X_i)$, read as $0$ where $\rho$ vanishes. Taking the expectation of the quadratic form of the matrix \eqref{eq:slabmatrix} in the vector $(c_i)$ gives
\[
 m\,v\int\frac{\abs h^2}{\rho}+m(m-1)\iint f(\abs{x-y})\,h(x)\overline{h(y)}\,dx\,dy\ \ge\ 0 .
\]
Dividing by $m^2$ and letting $m\to\infty$ shows that $x\mapsto f(\abs x)$ is a bounded function of positive type on $\R^{n-1}$. It is therefore equal almost everywhere to a continuous positive-definite function $g$ \cite[\S3.3, Corollary~3.21 and Proposition~3.35]{Folland}, which is radial, and by Bochner's theorem $g$ is the Fourier transform of a finite positive rotation-invariant measure $\nu$. Because $n-1\ge2$, the Fourier transform of the uniform measure on a sphere of positive radius tends to zero at infinity. By dominated convergence $g(x)\to c:=\nu(\{0\})\ge0$ as $\abs x\to\infty$. (In one dimension this fails: $\cos x$ is positive definite and has no limit.) The Euclidean statement behind this step, that a measurable isotropic covariance function in dimension at least two is the sum of a multiple of the indicator of the origin and a continuous function, is proved in \cite{GneitingSasvari}; see the references there for its history.

So there is a continuous function $g_0$ on $(0,\infty)$ with $g_0(r)\to c$ as $r\to\infty$ and $F(q)=g_0(\sqrt{-q})$ for almost every $q<0$.

\emph{Step D: splitting off the constant.} Almost surely no pair of points of $\eta$ has $Q(e-e')$ in the null set where $F(q)\ne g_0(\sqrt{-q})$. Fix such an $\eta$, and Gram vectors $\Phi_e$, $e\in\eta$, of the kernel $W(\eta;\cdot,\cdot)$. Choose points $e_1,e_2,\dots$ of $\eta$ with time coordinate in $[0,1]$ and spatial norm tending to infinity. For each fixed $e\in\eta$, $Q(e_j-e)\to-\infty$, hence $\ip{\Phi_{e_j}}{\Phi_e}\to c$. The vectors $\Phi_{e_j}$ have norm $\sqrt v$; let $\psi$ be a weak limit of a subsequence. Then $\ip{\psi}{\Phi_e}=c$ for every $e\in\eta$, and $\norm\psi^2$ is the limit of $\ip{\Phi_{e_j}}{\psi}=c$ along the subsequence. So the vectors $\Phi_e-\psi$ have Gram kernel $W(\eta;e,e')-c$.

Thus $W-c$ is a covariant positive-semidefinite two-point function. Its diagonal is $v-c$ and its spacelike part is $F-c$, which tends to zero at spacelike infinity. Theorem~\ref{thm:nogo} gives $W-c=a\,\ind{e=e'}$ with $a=v-c=\norm{\Phi_e-\psi}^2\ge0$.
\end{proof}

\paragraph{Remarks.}
(i) Both terms occur: independent variables at events give $a\,\ind{e=e'}$, and one global random variable shared by all events gives $c$.

(ii) No non-constant function of the interval and time orientation survives, however it is bounded or regularised. For the continuum vacuum two-point function of a free field evaluated at pairs of sprinkled points this is already visible in the $2\times2$ minors, since the function is unbounded near the light cone and an infinite sprinkling has pairs with arbitrarily small $\abs Q$. The theorem adds that no bounded modification helps: point evaluation of an invariant two-point function, with a finite diagonal, is never a state. Sampling smeared over diamonds (Section~\ref{sec:survives}) is not excluded.

(iii) The proof uses $n\ge3$ in three places: the determinism of spacelike pairs (Theorem~\ref{thm:rigidity}(b)), the mutually spacelike boosted copies of a spacelike vector (Lemma~\ref{lem:sep}, in Step~1 of Theorem~\ref{thm:nogo}), and the decay of spherical Fourier transforms in $n-1\ge2$ dimensions. Whether the classification holds for $n=2$ is open.

(iv) The theorem concerns kernels that depend on the sprinkling alone. With independent marks treated as part of the configuration, $v\,\ind{e=e'}+\kappa\,\ind{\text{same mark}}$ is a further example; averaged over the marks it is again of the form $a\,\ind{e=e'}+c$.

\begin{corollary}[no covariant state]\label{cor:nostate}
Let $n\ge3$. A rule as in Corollary~\ref{cor:causet}, with no clustering assumed, has $W_C(e,e')=a\,\ind{e=e'}+c$ for almost every sprinkling. In particular $W_C$ is real and symmetric. So no rule that depends only on the causal order assigns a state with finite $\langle\phi(e)^2\rangle$ to a scalar field with $[\phi(e),\phi(e')]=i\Delta(e,e')$, $\Delta\ne0$, on sprinklings of all of $\R^n$.
\end{corollary}

Theorem~\ref{thm:classification} uses covariance under the Poincar\'e group and nothing else. So the conclusion of Corollary~\ref{cor:nostate} holds for every rule that is a covariant function of the sprinkling, whether or not it depends only on the causal order: for example a rule that uses the intervals $Q(e-e')$ between the events.

\begin{corollary}[classical fields: every pair looks the same]\label{cor:pairs}
Let $n\ge3$ and let $(\eta,X)$ be as in Corollary~\ref{cor:classical}, with no clustering assumed.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\E[X_e^2\mid\eta]$ is finite, there is a constant $c$ with $\Cov(X_e,X_{e'}\mid\eta)=c$ for all $e\ne e'$.
\item The conditional joint law of $(X_e,X_{e'})$ given $\eta$ is one fixed law $\nu$, the same for every pair of distinct events, whatever their separation or causal relation, and it is symmetric under exchange.
\item $\nu$ is a mixture of product laws: $\nu=\int\mu\otimes\mu\,d\Pi(\mu)$ for a probability measure $\Pi$ on the laws of a single variable.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) is Theorem~\ref{thm:classification} applied to the conditional covariance. (b) For bounded real $\varphi,\psi$ apply Theorem~\ref{thm:classification} to the kernels $\E[\chi(X_e)\overline{\chi(X_{e'})}\mid\eta]$ with $\chi=\varphi$, $\psi$, $\varphi+\psi$ and $\varphi+i\psi$. Each is $a\,\ind{e=e'}+c$ with real $c$, and polarisation gives $\E[\varphi(X_e)\psi(X_{e'})\mid\eta]=\E[\psi(X_e)\varphi(X_{e'})\mid\eta]=\text{constant}$ for $e\ne e'$. A countable family of pairs $(\varphi,\psi)$ determines the joint law. (c) For every $m$, the variables at $m$ distinct events, put in uniformly random order, form an exchangeable $m$-tuple whose pairs have law $\nu$. By the finite form of de Finetti's theorem \cite[Theorem~(13)]{DiaconisFreedman}, $\nu$ is within total variation distance $1/m$ of a mixture of product laws (distance as a supremum over events; in the norm of Diaconis and Freedman the bound is $2/m$). The mixing measures are tight because the one-point marginal is fixed, so a limit point exists and $\nu$ is itself such a mixture.
\end{proof}

So at the level of pairs a covariant field on a sprinkling cannot be told apart from one that is independent and identically distributed given some global randomness. Whether this remains true for three or more events is not treated here (Section~\ref{sec:open}).

\section{What is not excluded, and open problems}\label{sec:open}

\subsection{Compact stabilisers}\label{sec:survives}

A timelike pair is of compact type, and by Theorem~\ref{thm:rigidity}(d) covariant functions of such a pair can depend on the sprinkling. Variables indexed by causal diamonds are the simplest example of covariant, finite-variance, non-trivial correlations. For timelike-separated $x,y\in\R^n$ let $D(x,y)$ be the causal diamond and $N(x,y)=\eta(D(x,y))$. Diamonds are compact, $g$ maps $D(x,y)$ onto $D(gx,gy)$ for $g\in G$, and the numbers of points of a Poisson process in two bounded sets have covariance equal to the volume of their intersection, so
\[
 \Cov\bigl(N(x,y),N(x',y')\bigr)=\vol\bigl(D(x,y)\cap D(x',y')\bigr).
\]
These variables are sums of uncorrelated event noise, and two of them are correlated only when their diamonds overlap. They do not propagate anything. They are indexed by all diamonds $D(x,y)$, with $x$ and $y$ arbitrary points of Minkowski space, so this is the Poisson counting measure smeared over a continuum of regions. A diamond between two sprinkled points is a causal interval, the object that causal-set theory already uses; we do not construct a model with propagating correlations on the causal intervals of a sprinkling. The example suggests putting the primitive variables of a model with exactly invariant, propagating correlations on objects with compact stabiliser. We have not proved that this is necessary: Theorem~\ref{thm:rigidity} concerns functions of the sprinkling, not random fields indexed by tuples.

\subsection{Open problems}\label{sec:problems}

\begin{enumerate}[leftmargin=*]
\item \textbf{Beyond pairs.} By Corollary~\ref{cor:pairs}, at the level of pairs a covariant field on a sprinkling ($n\ge3$) cannot be told apart from one that is independent and identically distributed given some global randomness. Is every covariant field of this form? Corollary~\ref{cor:classical}(c) proves it to all orders for covariant functions of independent marks. Three or more events are not treated here.
\item \textbf{Marked and decorated sprinklings.} Extend Theorem~\ref{thm:classification} to kernels that depend on independent marks, where $\ind{\text{same mark}}$ is a further example.
\item \textbf{General invariant point processes.} The proof of Theorem~\ref{thm:rigidity} uses the Poisson process only through the Mecke formula and the mixing of Lemma~\ref{lem:mixing}. For which other Poincar\'e-invariant point processes does its conclusion hold?
\item \textbf{$n=2$.} Remark~(iv) of Section~\ref{sec:remarks} needs sure decay, and the classification of Theorem~\ref{thm:classification} is open in $1+1$ dimensions. A pair of events in $1+1$ dimensions has trivial stabiliser, and the conclusions of Corollary~\ref{cor:pairs} are not known there.
\item \textbf{$\langle\phi^2\rangle$ in the Sorkin--Johnston state.} By Corollary~\ref{cor:nostate} there is no infinite-volume limit that is finite on the diagonal and independent of the exhaustion. Which of three things happens along an exhaustion by diamonds: the diagonal diverges at some or all elements, the limit fails to exist, or it exists and depends on the rest frame or the centre of the diamonds?
\item \textbf{Other symmetric spacetimes.} In de Sitter space the isometries fixing a point again form a non-compact group. Do Theorem~\ref{thm:rigidity} and Corollary~\ref{cor:nostate} have analogues for sprinklings of de Sitter space? The Sorkin--Johnston state has been studied numerically on such sprinklings \cite{SXY}. (In anti-de Sitter space the stabiliser of a point is also non-compact, but causal intervals between events far apart in time have infinite volume, so a sprinkling is not a locally finite order; there only the analogue of Theorem~\ref{thm:rigidity} can be asked.)
\item \textbf{Smeared correlators, and a model on causal intervals.} The results of Section~\ref{sec:twopoint} are about individual pairs of events, and by Theorem~\ref{thm:classification} a covariant positive-semidefinite kernel on the whole sprinkling has no structure to average. The question is about states of regions: do the Sorkin--Johnston functions of growing regions, averaged over many pairs at a given separation or smeared with test functions, converge to the Minkowski two-point function? Variables indexed by the causal intervals between sprinkled points are not excluded (Section~\ref{sec:survives}): is there a model with propagating correlations on them?
\end{enumerate}

\paragraph{Use of AI and verification.} AI tools developed the mathematical arguments, searched the literature and generated most of the text. No part of the argument has been checked and understood by a human. A separate AI-assisted reading of every proof in this paper found no errors. The statements attributed to the cited arXiv papers and to the three preprints on Zenodo were checked against those papers, against the full text where a particular statement or theorem number is quoted and otherwise against the abstract. The books and the journal articles that have no arXiv version were not re-opened. The results require independent review by specialists.

\end{document}